\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sums of two squares in an infinite totally real extension},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Sums of two squares in an infinite\\totally real extension}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real field in which it
is undecidable whether a prime is a sum of two squares,
even though univariate polynomials can be factored.
The same test works in its full ring of integers, where
each circle has only finitely many points.
We adjoin a point in two steps and impose ramification
in each step to force the heights of new elements to
tend to infinity.
Local conditions keep the remaining primes unrepresented.
The degree of unsolvability of the quadratic decision
problem over the field can be any computably enumerable
Turing degree.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote the manuscript and checked the finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Consider the two circles
\[
                 x^2+y^2=742351,\qquad x^2+y^2=71 .
\]
Both right hand sides are primes congruent to seven modulo
eight. Neither circle has a rational point. In a totally
real field of degree fourteen we can give the first circle
an integral point and still exclude every field point on
the second. In fact, let \(\theta\) be a root of
\[
          Y^7-28Y^5+224Y^3-448Y+182 .
\]
The choice \(x=4(1+25\theta)\) gives \(x^2<163216\)
at every embedding. We can adjoin the positive square
root of \(742351-x^2\) and retain an embedding into
\(\Q_{71}\), as we verify in Example~\ref{ex:circle51}.

Now repeat this procedure over an increasing sequence
of fields. Can we decide which circles eventually acquire
a point if we can factor every univariate polynomial over
the union? The answer is negative, even when all integral
points on each circle form a finite set and we know a
height bound for them.

\subsection{Background}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved the undecidability of
Hilbert's tenth problem over \(\Z\). For a fixed number
of unknowns the choice of the ring is important.
Sun and Xie~\cite[Theorem 1.1]{SX} give representations
with three unrestricted integers and one nonnegative
integer, and with five unrestricted integers.
We allow algebraic integers of unbounded degree in one
fixed extension. The results below leave open the problem
with three or four unrestricted ordinary integers.

Poonen~\cite{Poonen03} and Poonen and
Shlapentokh~\cite{PS35} used sets of allowed denominator
primes in Diophantine constructions over large subrings
of number fields. Miller~\cite[Theorem 4.1]{RM19} used
rings of rationals to relate halting problems to
Diophantine problems in prescribed degrees.
Here every prime remains a nonunit in the integer ring.
We vary the fields in which a circle acquires an integral
point. Number fields themselves have algorithms for
quadratic isotropy~\cite{Quad51}. The unknown stage at
which a point first appears matters in the union.

Widmer~\cite{Wid51} studied the Northcott property
through lower bounds for heights in towers, using a
relative discriminant estimate of Silverman. Vidaux and
Videla~\cite{VV51} related this property to Julia
Robinson's method for the undecidability of first-order
theories of rings of totally real integers. We study
existential equations of degree two and the distinction
between finiteness of a height search and an algorithm
for completing it.

\begin{definition}\label{def:height51}
Let \(M\) be an algebraic extension of \(\Q\) inside
\(\overline\Q\). Its ring of integers \(\mathcal O_M\)
consists of all its elements integral over \(\Z\).
For \(z\) of absolute degree \(d\), with conjugates
\(z_i\) and primitive integral minimal polynomial of
positive leading coefficient \(a\), put
\[
          H(z)^d=a\prod_{i=1}^d\max(1,|z_i|),
              \qquad h(z)=\log H(z).
\]
The Northcott property means that
\(\{z\in M:H(z)\le B\}\) is finite for each \(B\).
A computable presentation gives effective codes for
elements with computable equality and field operations.
A splitting algorithm here factors every nonzero
univariate polynomial into irreducibles.
\end{definition}

\subsection{Main results}

Fix any totally real number field \(K\). We use a
computably enumerable set \(W\) of nonnegative integers.
A test of Turing degree \(W\) and membership in \(W\)
can each be decided with the other as an oracle.

\begin{restated}{th:tower51}
There is a computable increasing sequence of primes
\(p_e\equiv7\bmod8\), depending only on \(K\), such
that from an enumeration of \(W\) one can construct
an infinite totally real extension \(M/K\) with the
Northcott property and a splitting algorithm satisfying
\[
       e\in W\ \Longleftrightarrow\
       p_e\in\{x^2+y^2:x,y\in\mathcal O_M\}
         \ \Longleftrightarrow\
       p_e\in\{x^2+y^2:x,y\in M\}.
\]
Integrality is decidable. A \(W\)-oracle lists each finite
height set at an integral bound, and any degree bound for
the algebraic integers in these sets computes \(W\).
\end{restated}

Figure~\ref{fig:circles51} shows how the construction
distinguishes degree and height. The prime degree \(n\)
increases with the stage. The height bound depends on the
label of the prime being represented. A small label can
wait arbitrarily long before being used.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}llp{6.3cm}@{}}
\toprule
Field & Relative degree & Condition at this step\\
\midrule
\(E\) & & A place of degree one above \(p\)\\
\(E(\theta)\) & \(n\) prime & At least \(\lfloor n/8\rfloor\) ramified quadratic factors above a large prime \(P\)\\
\(E(\theta,y)\) & \(2\) & Ramification at every prime above \(R\), and \(x^2+y^2=p\)\\
\bottomrule
\end{tabular}
\caption{One step of the tower. We take \(x=4(a+R^2\theta)\).
The two ramification conditions give separate lower bounds
for heights. The original place over \(p\) excludes a
quadratic subfield over \(E\) in the last field.}
\label{fig:circles51}
\end{figure}

\begin{restated}{th:quadratic51}
Over \(M\), solubility of one quadratic equation in
arbitrarily many variables has Turing degree \(W\).
The restriction to quadratic parts of rank at least
four is decidable. Over \(\mathcal O_M\), solubility,
counting and finite listing for quadratic equations
positive definite in the quadratic part at all real
embeddings each have Turing degree \(W\).
\end{restated}

\begin{restated}{th:dense51}
For \(p=p_e\), the smooth quadrics
\[
              X^2+Y^2-pZ^2-2p^2\sum_{j=4}^k W_j^2=p
                        \quad(k\ge3)
\]
have Zariski dense integral points for \(e\in W\)
and no integral points otherwise. For \(k\ge4\) each has
a rational point. The ternary equation and the smooth
affine quartic \(X^2+Y^2=p(Z^2+(ZT-1)^2)\) in four
variables retain the same distinction over every ring
between \(\mathcal O_M\) and \(M\).
\end{restated}

The proofs are independent of the variable bounds in
\cite{SX}. The index \(e\) is mapped computably to a
prime, with no assertion of a polynomial formula for
that map.

\section[Adjoining an integral point]{Adjoining a sum of two squares with large relative discriminant}
\label{sec:adj51}

We construct an increasing sequence of totally real number
fields. At one step we must represent a selected prime \(p\)
by two squares of algebraic integers. We also have to keep
an obstruction at other primes. Two further requirements
are that elements newly admitted at a late stage should
have large degree over the previous field, and that the
minimum height of new elements should tend to infinity.
The rates required of the degree and height will be different.

Write \(h\) for absolute logarithmic Weil height. We use
Silverman's discriminant inequality in the normalisation
of Widmer~\cite[(5)]{Wid51}. If \(F=E(z)\) has degree
\(m>1\) over the number field \(E\), then
\begin{equation}\label{eq:height51}
 h(z)\ \ge\
 \frac{\log N_{E/\Q}(\mathfrak d_{F/E})}{2[E:\Q]m(m-1)}
                 -\frac{\log m}{2(m-1)},
\end{equation}
where \(\mathfrak d_{F/E}\) is the relative discriminant.
We shall only use this inequality twice, in prime relative
degree and in relative degree two.

\subsection{A polynomial with many ramified roots}

For an even integer \(b\ge2\) put
\[
 C_0=2,\qquad C_1=Y,\qquad
 C_{j+1}=Y C_j-b^2 C_{j-1}.
\]
The polynomials of positive index are monic. They satisfy
\[
         C_j(2b\cos t)=2b^j\cos(jt).
\]
They leave enough room for the following finite prescriptions.
All polynomials and congruences in this subsection have
rational integer coefficients unless a residue field is specified.

\begin{lemma}\label{lem:roots51}
Let \(E\) be a number field. At finitely many odd rational
primes \(q\) prescribe a residue for a polynomial \(f\)
modulo a monic polynomial over \(\mathbb F_q\) of fixed
positive degree. Let \(M_0\) be any finite bound.
For every sufficiently large odd prime \(n\) there are a
prime \(P>M_0\) unramified in \(E\) and a monic \(f\) of
degree \(n\) satisfying all the prescriptions and the
following conditions.
\begin{enumerate}
\item All its roots lie in \((-2b,2b)\). It is Eisenstein
at two.
\item \(P>b^{n/16}\). At every place of \(E\) over \(P\)
there are at least \(\lfloor n/8\rfloor\) distinct ramified
quadratic factors of \(f\) over the completion, counting
factors rather than isomorphism classes.
\end{enumerate}
The assertion is effective by a search over \(n,P,f\).
\end{lemma}
\begin{proof}
Put \(l=\lfloor n/2\rfloor\) and \(j=\lfloor n/8\rfloor\).
By Bertrand's postulate choose
\(b^{n/16}<P<3b^{n/16}\). For large \(n\) this prime
exceeds \(2n\), all prescribed primes, all primes ramifying
in \(E\), and \(M_0\). Set
\[
          A(Y)=\prod_{u=1}^{j}(Y-u).
\]
By polynomial division over \(\mathbb F_P\) choose a monic
\(B\) of degree \(n-2j\) such that
\(\deg(C_n-A^2B)\le l\) in that field. We can take the
quotient and then vary its constant coefficient, since
\(2j\le l\). Choose that coefficient so that
\(B(1),\ldots,B(j)\) are all nonzero. There are at most
\(j\) forbidden values.

We will take \(f=C_n+D\) with \(\deg D\le l\).
Lift \(B\) integrally so that \(C_n-A^2B\) has degree at
most \(l\) over \(\Z\). This is possible by using the
integer quotient in the same division and changing only
the constant coefficient. Prescribe
\[
                D\equiv A^2B+P-C_n\pmod {P^2}.
\]
Then \(f(u)\) has valuation one at \(P\), \(f'(u)\) is
divisible by \(P\), and the reduction has a root of
multiplicity exactly two at \(u\) for \(1\le u\le j\).
By Hensel factorisation the factor lifting \((Y-u)^2\)
is Eisenstein after the shift by \(u\), since the
complementary factor is a unit there. This holds over
each completion of \(E\) at \(P\) by unramifiedness.

For the fixed odd primes, prescribe \(D\) to equal the
corresponding remainder of the desired residue minus
\(C_n\), coefficientwise modulo that prime. These
remainders have degree at most \(l\) for large \(n\).
Finally require \(D\equiv2\bmod4\) as a polynomial.
Since \(C_n\equiv Y^n\bmod4\), this gives the desired
Eisenstein condition. All congruences together fix one
polynomial class of degree at most \(l\) modulo \(cP^2\)
with \(c\) independent of \(n\).

Use the integral triangular basis \(1,C_1,\ldots,C_l\)
to take a representative with coefficients bounded by
\(cP^2\) in this basis. Throughout \([-2b,2b]\),
\[
                 |D|\le cP^2(1+2l b^l)<2b^n
\]
for sufficiently large \(n\). At the \(n+1\) arguments
\(2b\cos(u\pi/n)\), \(0\le u\le n\), the values of
\(f\) therefore alternate in sign. This gives \(n\)
distinct real roots in the interval. All tests admit
exact implementations, including root counting by
Sturm's theorem.
\end{proof}

\subsection{Keeping low-degree elements out}

\begin{lemma}\label{lem:adjoin51}
Let \(E\) be totally real. Suppose \(p,R\) are distinct
odd primes greater than three, \(p\equiv7\bmod8\),
\(E\) has an embedding into \(\Q_p\), and \(R\) is
unramified in \(E\). Let \(a\in\Z\) and a power of two \(b\ge2\)
satisfy
\begin{equation}\label{eq:room51}
       v_R(p-16a^2)=1,\qquad
       16(|a|+2bR^2)^2<p .
\end{equation}
Let \(D\) be any finite set of odd primes excluding
\(p,R\), and \(D_0\subseteq D\) a subset of primes greater
than eleven unramified in \(E\). There are effectively constructible totally real
extensions
\[
           E\ \subset\ F=E(\theta)\ \subset\ L=F(y)
\]
of respective degrees \(n,2\), with \(n\) an arbitrarily
large prime, having the following properties.
\begin{enumerate}
\item For \(x=4(a+R^2\theta)\) we have
\(x,y\in\mathcal O_L\) and \(x^2+y^2=p\).
\item Every place of \(E\) above a prime in \(D\)
has an extension to \(L\) of local degree one.
All primes of \(D_0\) are unramified in \(L\).
All dyadic completions of \(L\) contain \(\sqrt{-1}\).
If a dyadic completion of \(E\) already contains
\(\sqrt{-1}\), it has an extension to \(L\) of odd
local degree.
\item Every \(z\in L\setminus E\) satisfies
\([E(z):E]\ge n\).
\item For \(n\ge17\) every \(z\in L\setminus E\) satisfies
\begin{equation}\label{eq:heightstep51}
 h(z)\ \ge\ \min\left\{
          \frac{\log b}{512}-1,\
          \frac{\log R}{4}-1\right\}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(x(Y)=4(a+R^2Y)\) and
\(g(Y)=p-x(Y)^2\). We explain the finite local
conditions on \(f\) in Lemma~\ref{lem:roots51}.

\paragraph{Retaining places.}
For each \(q\in D\) choose \(t_q\in\mathbb F_q\)
with \(g(t_q)\) a nonzero square. Indeed \(x(Y)\)
ranges over the field, and the equation \(u^2+v^2=p\)
over \(\mathbb F_q\) has \(q-\chi_q(-1)\) solutions,
where \(\chi_q\) is the quadratic character. This follows
from the split product or the norm from \(\mathbb F_{q^2}\).
At most two solutions have \(v=0\), so the choice is
possible also for \(q=3\). We want \(t_q\) to be a simple
root of the reduction. For \(q\in D_0\) we also require
that \(f\bmod q\) be separable and prime to \(g\bmod q\).

For \(q\in D\setminus D_0\) prescribe the residue
\(Y-t_q\) modulo \((Y-t_q)^2\). For \(q\in D_0\)
exclude \(t_q=\pm2b\) as well, which costs at most
four solutions and is possible by the size assumption.
We require the full reduction
\[
                     f\equiv C_n-C_n(t_q)\pmod q .
\]
This is permitted in the proof of Lemma~\ref{lem:roots51},
since the desired perturbation modulo \(q\) is constant.
Take \(b\) prime to these \(q\), as well as to \(R,p\).

To check this choice, in odd characteristic prime to \(b\)
write \(Y=b(v+v^{-1})\). Then
\(C_n(Y)=b^n(v^n+v^{-n})\). If \(Y\in\mathbb F_{q^2}\),
then \(v\in\mathbb F_{q^4}^{\times}\). For \(n>q^4\)
prime, taking \(n\)-th powers permutes this last group.
Hence \(C_n\) is injective on \(\mathbb F_{q^2}\), since
\(v\) is determined up to inversion. Both roots of \(g\)
belong to that field and are different from \(t_q\).
Furthermore the only possible critical values are
\(\pm2b^n\), by differentiating the formula away from
\(v=\pm1\) and evaluating at those two points.
Neither is \(C_n(t_q)\) by injectivity. This proves
the required separability and coprimality.

\paragraph{Two distinguished primes.}
At \(R\) take \(f\equiv C_n\), which is separable by
the critical value calculation. At \(p\) put
\(t_p=-a/R^2\bmod p\) and take \(f\equiv C_n-C_n(t_p)\).
Again \(t_p\ne\pm2b\), since \(a\pm2bR^2\) are strictly
smaller than \(p\) in absolute value and nonzero by
\(R\nmid a\). Take \(n\) larger than \(p^4,R^4\), all \(q^4\) for \(q\in D_0\), and
\([E:\Q]\). Use Lemma~\ref{lem:roots51} with the stated
constant perturbations, keeping its new \(P\) distinct
from all primes used so far.

Let \(\theta\) be a root of \(f\). Its degree over
\(\Q\) is the prime \(n>[E:\Q]\), so its degree over
\(E\) is also \(n\), by the tower law. Put
\(y=\sqrt{g(\theta)}\). This gives an integral point,
and all conjugates of \(g(\theta)\) are positive by
\eqref{eq:room51}. The field \(F\) is unramified over
\(R\), and at every prime over \(R\) the valuation
of \(g(\theta)\) is exactly one because
\(g(\theta)\equiv p-16a^2\bmod R^2\).
Thus \(L/F\) is quadratic and ramified there.

At the primes of \(D\) the chosen simple root lifts
over \(\Q_q\) and \(g\) there has a square root over
\(\Q_q\). The same choices in every completion of \(E\)
give local degree one. At \(D_0\) the separability of the
entire reduction and the unit condition on every value
of \(g\) imply unramifiedness in both steps.
At dyadic places \(g(\theta)=-1\bmod8\), so
\(-g(\theta)\) is a local square by Hensel's lemma.
All completions of \(L\) above two contain \(\sqrt{-1}\).
Where \(E\) already has this property, choose an odd
local degree in the extension of odd degree \(n\), using
the sum of local degrees, and the quadratic step splits.

\paragraph{Degrees of new elements.}
It remains to exclude a hidden quadratic extension of
\(E\) in \(L\). Work in the splitting field of \(f\)
over \(E\), and write the roots as \(\theta_i\).
At the specified degree-one place over \(p\), the splitting
field is locally unramified because \(f\bmod p\) is
separable. At a place above it exactly one root reduces
to \(t_p\). For this root \(g(\theta_i)\) has valuation
one, and for every other root the valuation is zero.
By transitivity the same holds with any prescribed root
singled out at some place. Thus the \(n\) values are
independent modulo squares. Adjoining their square roots
allows independent changes of sign, by the elementary
multiquadratic extension theorem.

The \(2n\) embeddings of \(L\) over \(E\) form pairs
indexed by the \(n\) roots. A block for the Galois action
which meets two pairs must contain both points of each
pair it meets. Indeed a change of sign on one pair fixes
the point in the other, so it preserves the block. The
indices in a union of pairs forming a block are themselves
a block of a transitive action of prime degree \(n\).
Consequently the only block sizes are \(1,2,2n\).
The embeddings restricting to a fixed embedding of
\(E(z)\) form a block of size \([L:E(z)]\). This proves
(iii).

\paragraph{Heights.}
Above each prime of \(E\) dividing \(P\) the ramified
quadratic factors contribute at least \(\lfloor n/8\rfloor\)
to the relative discriminant exponent of \(F/E\).
All these primes are unramified over \(\Q\). Therefore
\[
       N_{E/\Q}(\mathfrak d_{F/E})
                   \ge P^{\lfloor n/8\rfloor [E:\Q]} .
\]
Every \(z\in F\setminus E\) generates \(F/E\). Use
\eqref{eq:height51} with \(\lfloor n/8\rfloor\ge n/16\)
and \(\log P>(n/16)\log b\). This gives the first
bound in the minimum. Every \(z\in L\setminus F\)
generates \(L/F\), and
\(N_{F/\Q}(\mathfrak d_{L/F})\ge R^{[F:\Q]}\).
The second bound follows in the same way.
\end{proof}

\section[Deciding quadratics in an infinite extension]{A common prime sequence and finite integral circles}
\label{sec:tower51}

Let \(K\) be any given totally real number field, possibly
\(\Q\). Write \(H(z)=\exp h(z)\) for absolute multiplicative
height. For an algebraic extension \(M\) let \(\mathcal O_M\)
be the integral closure of \(\Z\) in \(M\). We use
\(\mathbb N=\{0,1,\ldots\}\). All claims about computing
with elements of a union use finite layers with explicitly
given inclusions.

\begin{theorem}\label{th:tower51}
There is a computable strictly increasing sequence of primes
\(p_e\equiv7\bmod8\), depending only on \(K\), with the
following property. From any enumeration of a computably
enumerable set \(W\subseteq\mathbb N\) one can construct
an infinite totally real algebraic extension \(M/K\) such that
\begin{equation}\label{eq:circle51}
 \begin{split}
  e\in W&\quad\Longleftrightarrow\quad
       p_e=x^2+y^2\quad\text{for some }x,y\in\mathcal O_M\\
       &\quad\Longleftrightarrow\quad
       p_e=x^2+y^2\quad\text{for some }x,y\in M .
 \end{split}
\end{equation}
The following assertions hold simultaneously.
\begin{enumerate}
\item \(M\) has a computable presentation with an algorithm
for factorisation of univariate polynomials. Integrality
and the one-variable existence problem over \(\mathcal O_M\)
are decidable.
\item \(M\) has the Northcott property. For each \(B\ge1\)
there are only finitely many \(z\in M\) with \(H(z)\le B\).
In particular every circle in~\eqref{eq:circle51} has
only finitely many integral points.
\item With a membership oracle for \(W\) one can compute
the complete list at every positive integer height bound
\(B\). Conversely any upper bound function for the absolute
degrees in these lists computes \(W\), even if it bounds
only algebraic integers.
\end{enumerate}
\end{theorem}

\begin{proof}
The construction has stages \(s=0,1,\ldots\).
A label \(j\) is assigned at stage \(j\). Even labels
are to be used unconditionally. The label \(2e+1\) is
to be used exactly when \(e\) is enumerated in \(W\).
Using a label means performing the extension of
Lemma~\ref{lem:adjoin51} once. No label is used twice.

\paragraph{Assigning primes independently of the enumeration.}
Construct a tree of possible finite histories. The empty
history has field \(K\). At stage \(j\) there are finitely
many histories ending in number fields \(E\). Take a prime
\(R_j\equiv1\bmod4\) greater than \(11,2^{j+1}\) and all
previously assigned primes, unramified in every such \(E\).
Put \(b_j=2^{j+1}\). Choose \(a_j\) with
\[
                16a_j^2\equiv-1\bmod R_j,\qquad
                16a_j^2\not\equiv-1\bmod R_j^2 .
\]
This is possible by lifting a nonzero simple root and
avoiding its unique root lift. Choose a prime
\(\pi_j>R_j\) splitting completely in every \(E\)
and satisfying
\[
   \pi_j\equiv-1\bmod 8R_j^2,\qquad
       \pi_j>16(|a_j|+2b_jR_j^2)^2 .
\]
For existence, take the compositum of the normal closures
of the current fields and the cyclotomic field of conductor
\(8R_j^2\). Complex conjugation fixes the totally real
normal closures and acts by inversion on the roots of
unity. Chebotarev's theorem applied to its conjugacy class
gives the required primes~\cite{Cheb51}. All conditions are
effective tests, so one may take the first qualifying prime.
Set \(p_e=\pi_{2e+1}\).

At stage \(s\), following the assignment, allow a history
to use any one unused label \(j\le s\), or to do nothing.
At stage zero use label zero. To use \(j\) take the data
\[
       (p,R,a,b)=(\pi_j,R_j,a_j,b_j)
\]
in Lemma~\ref{lem:adjoin51} and choose \(n>s+17\).
For \(D\) use all other assigned primes, including both
types, and all odd primes at most \(s\), omitting \(p,R\).
For \(D_0\) use the \(R_i\) belonging to the other unused
labels. When \(j\) was assigned, \(\pi_j\) split completely
and \(R_j\) was unramified. Part (ii) of that lemma preserves
a degree-one place above \(\pi_j\) and unramifiedness above
\(R_j\) until label \(j\) is used. The inequality and the
valuation in~\eqref{eq:room51} hold by construction.
Fix a deterministic search order at each node. This finite
procedure constructs the next level of the tree. Its cost
can be very large, but the sequence of assigned primes has
no dependence on \(W\).

\paragraph{Choosing the path.}
At stage \(s\) simulate the enumeration for \(s\) steps.
Among the assigned unused labels which are even or whose
required event has already occurred, use the least one if
there is any. Each required event eventually leads to a
step since there are only finitely many smaller labels.
Let \(M\) be the union on this path. The even labels give
infinitely many nontrivial extensions.

On a positive input, the step for \(2e+1\) provides the
two algebraic integers of~\eqref{eq:circle51}. On a negative
input there remains a place of local degree one above
\(p_e\) at every finite layer from its assignment onwards.
Over \(\Q_{p_e}\) a nonzero sum of two squares has even
valuation, since \(-1\) is a nonsquare in its residue field.
A hypothetical point in \(M\) would be defined in one
finite layer, giving a contradiction.

\paragraph{Computing in the union.}
Use exact arithmetic on finite number fields and their
specified embeddings. To give a unique code, reduce each
element to its earliest layer, which uses finite-dimensional
linear algebra. Integrality is tested by the minimal
polynomial over \(\Q\).
If a polynomial of degree \(d\ge1\) has coefficients in
one layer, pass to a layer after stage \(d!\) containing
them. No later layer can contribute a new element of
degree at most \(d!\) over this layer. At its first
appearance that element would have degree at most \(d!\)
even over the immediately preceding layer, contradicting
Lemma~\ref{lem:adjoin51}(iii). Every coefficient of every
monic divisor of the normalised polynomial lies in a
splitting field of degree at most \(d!\). Hence factorisation
over the chosen layer is final. Linear factors and the
integrality test give the one-variable assertion.

\paragraph{Height and the time of an event.}
By~\eqref{eq:heightstep51}, when label \(j\) is used
every newly admitted element has
\[
             h(z)\ge (j+1)(\log 2)/512-1 .
\]
Each label is used at most once. For a fixed height bound
this leaves just finitely many relevant stages. Their
union is contained in a number field, giving the Northcott
property. An integral point on the circle satisfies
\(H(x),H(y)\le\sqrt{p_e}\), by applying every real embedding
and using integrality at the finite places.

Given an integer \(B\ge1\), take \(J\) so large that
\(2^{(J+1)/512}>3B\). Use the \(W\)-oracle on odd labels
up to \(J\) and wait until every required label up to
\(J\) has been used. All elements of height at most \(B\)
are now in the resulting number field. They can be listed
there. Indeed for absolute degree \(d\) each coefficient
of the primitive minimal polynomial has absolute value
at most \(2^d B^d\), by expanding the polynomial and
using the product formula for the height. The height
comparison is exact by computing the positive real
algebraic number \(H(z)^d\).

Conversely take the proposed degree bound at \(B=p_e\).
The same coefficient estimate and the splitting algorithm
give a finite list containing all integral coordinates
of a possible solution. Test integrality and the equation
on all pairs. This decides \(W\). No effective rate at
which the labels tend to infinity along the path has been
used in constructing the field.
\end{proof}

\begin{example}\label{ex:circle51}
A small instance of the local construction uses \(E=\Q\),
\(n=7,\ b=2,\ a=1,\ R=5\), and
\[
  p=742351,\qquad q=71,\qquad
  f(Y)=Y^7-28Y^5+224Y^3-448Y+182 .
\]
Both primes \(p,q\) are seven modulo eight. Here \(f=C_7+182\)
and \(182<2\cdot2^7\), so all roots are in \((-4,4)\).
The polynomial is Eisenstein at two and separable modulo
\(5,71,p\). Also \(v_5(p-16)=1\) and
\(16(1+25\cdot4)^2=163216<p\). Modulo \(p\) the simple
root \(29694\) gives \(1+25\cdot29694=p\). Modulo \(71\)
the simple root \(25\) gives
\[
            p-16(1+25\cdot25)^2\equiv40\equiv18^2\bmod71 .
\]
Consequently for any root \(\theta\) of \(f\) the field
\[
       \Q\big(\theta,\sqrt{742351-16(1+25\theta)^2}\big)
\]
is totally real of degree fourteen. It represents \(742351\)
as a sum of two integral squares and still embeds in
\(\Q_{71}\), ruling out even a field representation of \(71\).
The sign and block argument in Lemma~\ref{lem:adjoin51}
excludes new elements of degrees two through six.
The example only needs separability modulo five, which
holds directly. It does not impose the additional large
discriminant prime of Lemma~\ref{lem:roots51}.
\end{example}

\subsection{The degree of the decision problem}

We say that a decision problem has Turing degree \(W\)
if it and membership in \(W\) compute one another.
For a listing problem we require a single algorithm with
the same oracle returning the entire finite list, and a
converse reduction using any such listing algorithm.

\begin{theorem}\label{th:quadratic51}
For \(M,W\) in Theorem~\ref{th:tower51} the following
problems have Turing degree \(W\).
\begin{enumerate}
\item Deciding the existence of a zero over \(M\) of one
polynomial of degree at most two over \(M\), with any
finite number of unknowns.
\item Deciding solubility, counting solutions, or listing
all solutions over \(\mathcal O_M\) of an affine quadratic
equation over \(M\) whose quadratic part is positive
definite at every real embedding.
\end{enumerate}
In both cases the circles in~\eqref{eq:circle51} alone
give the lower bound. In (i), restricting to quadratic
parts of rank at least four gives a decidable problem.
\end{theorem}
\begin{proof}
For (ii), complete the square in a number field of
definition \(E\). Under each of its real embeddings a
solution is contained in a computably bounded box.
For example one can bound the translated Euclidean norm
using the smallest eigenvalue of the quadratic part and
then undo the translation. All conjugates of each
integral coordinate are therefore bounded. This gives
an integer bound for \(H\) and part (iii) of
Theorem~\ref{th:tower51} now gives the list. Each
solution is counted once by using the canonical codes.

For (i), diagonalise the quadratic part and translate
to remove linear terms on its nonsingular subspace.
A remaining linear term in the radical gives an immediate
solution. Constants and a zero target are immediate as
well. Rank one is handled by the splitting algorithm.
Thus consider a nonsingular form \(Q\) of rank \(d\ge2\)
and a target \(c\ne0\). The condition is isotropy of
\(\Phi=Q\perp\langle-c\rangle\). Indeed, a nonzero
isotropic vector with last coordinate zero already makes
\(Q\) isotropic, in which case it contains a hyperbolic
plane and represents all scalars.

Take a finite layer \(E\) after stage zero containing
all coefficients. At the real places definiteness of
\(\Phi\) is a permanent obstruction, since every embedding
extends and all later fields are totally real. If
\(d\ge4\), a form of dimension at least five over a
nonarchimedean completion of a number field is isotropic.
The Hasse--Minkowski theorem thus decides this case over
\(E\) by the real tests alone~\cite{Quad51}.

In the remaining cases form a finite set \(T\) of rational
primes containing two and all primes under the finite
places at which some nonzero diagonal coefficient of
\(\Phi\) is not a unit. Outside \(T\) isotropy follows
from nonsingular reduction in dimension at least three
over a finite field of odd characteristic and Hensel
lifting. Once a place is isotropic, all its extensions
are isotropic.

Using the oracle, pass to a finite layer \(E'\) after
stage \(\max T\) and after every label that will be used
with \(\pi_j\in T\) or \(R_j\in T\). Only finitely many
labels need to be checked since the prime lists increase
effectively. Apply the ordinary number field algorithm for
isotropy to \(\Phi\) over \(E'\)~\cite{Quad51}.
An affirmative answer persists. In case of a negative
answer there is a real obstruction or a finite obstruction
over a prime of \(T\). Each obstructing finite place now
has a continuation of odd local degree through every later
step, by Lemma~\ref{lem:adjoin51}(ii). At two we used
the compulsory first step.

For clarity, anisotropy survives odd degree extension.
Otherwise choose a counterexample of least odd extension
degree \(u\) over the given local field. Represent an
isotropic vector by relatively prime coordinate polynomials
of degrees less than \(u\) modulo an irreducible polynomial
of degree \(u\). Evaluating the form gives a nonzero
polynomial of twice the largest coordinate degree, since
the leading coefficients cannot be isotropic over the base.
Dividing by the irreducible polynomial leaves a polynomial
of positive odd degree less than \(u\). An irreducible
factor of odd degree yields a smaller counterexample,
as the coordinate polynomials have no common factor.
Thus a negative answer persists at every finite layer,
and hence in the union. The converse reductions follow
from~\eqref{eq:circle51}.
\end{proof}

\section[Three and four variables over the full integer ring]{Three and four variables over the full ring of integers}
\label{sec:dense51}

The finite circles give two ways of passing to higher
dimensions. First we keep degree two over the integer
ring. Then we change the fourth variable so that the
equivalence holds even over the field. In both constructions
the integral points are dense on affirmative inputs.

For an integer \(p>0\) and \(k\ge3\) define the quadric
\begin{equation}\label{eq:quad51}
 X^2+Y^2-pZ^2-2p^2\sum_{j=4}^{k} W_j^2=p .
\end{equation}
For \(k=3\) the sum is empty. We also use the quaternary
quartic
\begin{equation}\label{eq:quartic51}
               X^2+Y^2=p\big(Z^2+(ZW-1)^2\big).
\end{equation}

\begin{theorem}\label{th:dense51}
Let \(M,W_0\) be the field and the set denoted by \(M,W\)
in Theorem~\ref{th:tower51}, and set \(p=p_e\).
\begin{enumerate}
\item In every dimension \(k-1\ge2\), the integral
points of~\eqref{eq:quad51} over \(\mathcal O_M\) are
empty for \(e\notin W_0\) and Zariski dense for
\(e\in W_0\). The projective closure is a smooth quadric.
\item The ternary equation in (i) and the quaternary
equation~\eqref{eq:quartic51} have the same emptiness
and density assertions over every ring
\(\mathcal O_M\subseteq A\subseteq M\). The quartic
is smooth and geometrically integral as an affine
hypersurface.
\item For \(k\ge4\) the quadric in (i) has a rational
point over \(\Q\) for every input.
\end{enumerate}
\end{theorem}
\begin{proof}
At \(e\notin W_0\) use a degree-one place over \(p\)
in a finite layer containing any proposed point.
The right hand side of
\[
        X^2+Y^2=p\left(1+Z^2+2p\sum_{j=4}^k W_j^2\right)
\]
has valuation one if all coordinates are integral.
For \(k=3\) it has odd valuation even without integrality
since \(1+Z^2\) is a nonzero sum of two squares in
\(\Q_p\). These conclusions contradict the parity of
the valuation on the left. On the quartic the two terms
\(Z\) and \(ZW-1\) never vanish together, so the same
parity obstruction works over the field.

On an affirmative input write \(p=x^2+y^2\) with
\(x,y\in\mathcal O_M\). Neither is zero. Indeed
\(\sqrt p\) cannot appear in the tower after assignment
by the degree assertion in Lemma~\ref{lem:adjoin51},
and it is absent at assignment by the local degree-one
place. The point with \(X=x,Y=y\) and all other coordinates
zero is on both hypersurfaces.

\paragraph{Producing dense integral points on the quadric.}
For \(D=p\) or \(2p^2\) choose an integral solution
\(u>1,v>0\) of \(u^2-Dv^2=1\), by Pell's theorem.
On a pair \(A,B\) occurring with signs and coefficients
\(A^2-DB^2\) the map
\[
                  (A,B)\longmapsto (uA+DvB,vA+uB)
\]
and its inverse are integral. Its powers are Zariski
dense in the corresponding one-dimensional torus
over \(\overline\Q\), since in the coordinates
\(A\pm\sqrt D B\) they scale by reciprocal powers of
a number greater than one. The geometric closure of
the integral points is therefore stable under the
whole torus for each pair
\[
                 (X,Z),\quad(Y,Z),\quad(X,W_j).
\]
To see this, fix a point of the closure. Its orbit
map is a morphism and the preimage of the closure is
closed and contains every integral power.

Apply the first map once to get a point with \(XZ\ne0\).
At this point the tangent vectors of the first two tori
in the three coordinates are \((pZ,0,X)\) and
\((0,pZ,Y)\). Each additional torus supplies a vector
with \(W_j\)-component \(X\) and all other \(W\)-components
zero. The map obtained by applying the torus elements in a fixed
order to this point therefore has differential of rank \(k-1\).
Its image is dense in the geometrically integral quadric
by dimension. The projective equation has full rank
\(k+1\), proving the smoothness assertion. For \(k\ge4\)
this rank is at least five and the form is indefinite,
so Hasse--Minkowski gives a rational point already over
\(\Q\). If initially at infinity, isotropy of the
quadratic part gives a hyperbolic plane and hence an
affine point.

\paragraph{The fourth coordinate over the field.}
Fix any ordinary integer \(w\) for \(W\) and put
\(A=1+w^2,\ H=AZ-w\). The quartic fibre is
\[
              A(X^2+Y^2)-pH^2=p,\qquad
              H\equiv-w\bmod A
\]
for integral solutions, using the congruence in
\(\mathcal O_M\). The integer \(pA\) is nonsquare,
since \(p\nmid A\). Take a positive power of a nontrivial
Pell unit \(u+v\sqrt{pA}>1\) of norm one so that \(u\equiv1\)
and \(v\equiv0\bmod A\). This is possible by finiteness of
the unit group of the quotient of the quadratic order
modulo \(A\), with no condition for \(A=1\). The maps
\[
       (X,H)\longmapsto(uX+pvH,AvX+uH)
\]
and their analogues using \(Y\) preserve both the
equation and the congruence. The fibre contains the point
\((x,y,-w)\) in these coordinates. If necessary use the
first map at \(w=0\) to make \(H\ne0\).
At any such point the two tangent vectors
\((pH,0,AX)\) and \((0,pH,AY)\) are independent.
The same orbit argument gives dense integral points in
each of these fibres.

Over \(\overline\Q\) the left side \(X^2+Y^2\) becomes
a product of two independent variables. The resulting
equation \(UV=p(Z^2+(ZW-1)^2)\) is irreducible by
primitivity as a linear polynomial in \(U\). At a
singularity we would have \(X=Y=0\), and neither \(Z\)
nor \(ZW-1\) could vanish. The derivative in \(W\)
would then be nonzero. This proves smoothness. Infinitely
many distinct two-dimensional fibres cannot be contained
in a proper closed subset of this integral threefold.
\end{proof}

\begin{corollary}\label{cor:min51}
There is a computable totally real algebraic number field
of infinite degree with the Northcott property for which
the following statements hold.
\begin{enumerate}
\item Over its full ring of integers the least number of
unknowns for undecidability is two. For every fixed \(k\ge2\)
degree two suffices even under the promise of smooth
projective closure and full rank of the quadratic part.
For \(k\ge3\) the assertion holds with the further promise
that the integral points are empty or Zariski dense.
\item Over the field itself two unknowns and degree two
are again enough. Rank three of the quadratic part is
the largest rank for which quadratic solubility can be
undecidable over this field.
\end{enumerate}
In both assertions the negative decision results already
hold for polynomials with ordinary integer coefficients.
\end{corollary}
\begin{proof}
Take \(W_0\) to be a computably enumerable complete set.
Use the circles and Theorems~\ref{th:quadratic51}
and~\ref{th:dense51}. One-variable solubility was decided
in Theorem~\ref{th:tower51}. Linear equations over the
integer ring are also decidable. In a finite layer
containing the coefficients, test membership of the target
in the ideal they generate. If membership fails, some
prime ideal gives a strict valuation obstruction which
persists in all extensions. The zero ideal is immediate.
\end{proof}

The coefficients \(p_e\) are computable from \(e\).
We do not obtain polynomial dependence on the original
program index. The construction uses no localisation of
the ring of integers. It does use unbounded degrees over
\(\Q\). The finite layers separately have the usual
decision algorithms for field quadratics, and the
argument does not decide the three- or four-unknown
problem over the ordinary integers.

\section*{Reproducing the example}
Run \texttt{python3 -B checks/check\_circle51.py} in the
source directory, with assertions enabled. The expected
output is \texttt{checks/circle51.json}. The program
checks the primes by trial division, the real roots by
rational sign changes, separability by polynomial division
and the local values by integer arithmetic. It does not
compute the infinite field or test the general height bound.
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}